\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Sharp decision curves with a Brier score and imperfect calibration},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}

\newcommand{\ind}{\mathbf{1}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Decision curves with calibration error]{Sharp decision curves with a Brier score and imperfect calibration}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\begin{document}
\begin{abstract}
We characterize the joint range of net benefits at a finite grid of strict thresholds from grouped score ranges and means, event rates, an aggregate Brier score and bounds on mean absolute calibration error. A finite second-order cone system respects atoms at the thresholds and distinguishes feasibility from membership in the closure. Six scores per group cell suffice. Under perfect calibration we also give a two-score reduction and an explicit variance price for a single decision gain.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & A finite cone test for strict decisions under imperfect calibration & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:A]{Theorem A} & A simultaneous test for a finite grid of decision thresholds & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Closed variance price of a single threshold gain & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
For a calibrated probability $S$ of a binary event $Y$, acting when $S>t$ earns expected net payoff $\E (S-t)_+$ if acting pays $Y-t$~\cite{ve}. Threshold scores underlie the forecast comparisons in \cite{e}. What survives aggregation and imperfect calibration? It is related to the moment problem for call prices \cite[Theorems~5 and~6]{b}.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\draw[->] (-.2,0)--(5,0) node[right]{$s$};
\draw[->] (0,-.1)--(0,2.5);
\draw[hot] (0,0)--(2,0)--(4.5,2);
\draw[ash,dashed](2,0)--(2,2.2);
\node[below]at(2,0){$t$};
\node at(2.6,2.82){payoff fixed by cell means};
\begin{scope}[shift={(7,0)}]
\fill[mist] (0,0)--(4,2.4) parabola bend (0,0) (0,0);
\draw[cool] (0,0) parabola (4,2.4);
\draw[hot](0,0)--(4,2.4);
\draw[<->,thick](2.1,.66)--(2.1,1.26);
\node[pt]at(2.1,.66){};
\node[markpt]at(2.1,1.26){};
\node[below] at(2.1,0){cell mean};
\node[left]at(1.9,1.2){chord};
\node[right]at(3,1){$s^2$};
\end{scope}
\end{tikzpicture}
\caption{Split at the kink. Holding each cell mean fixed freezes the payoff. At a fixed cell mean the vertical segment ranges from its square to the chord, after translating the cell to start at zero.}\label{fig:key}
\end{figure}
\endgroup
\section{The whole grid}
Let $G$ have masses $w_g>0$ on finitely many groups. Assume $\Pr(Y=1\mid S,G)=S$, with $S\in[L_g,H_g]\subseteq[0,1]$ in group $g$ and group mean $\mu_g$. A Brier score $B=\E(Y-S)^2$ fixes $M=\E S^2=\sum_g w_g\mu_g-B$~\cite{mur}.
Split each group range at the interior thresholds. Allow adjacent closed cells to share endpoints. Use one singleton cell for a singleton range. For each cell $I=[a,b]$ use variables $p_I,x_I$ for conditional mass and first moment, with group understood.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
A vector $C_j$ at thresholds $t_j$ is attainable if and only if nonnegative masses and first moments satisfy
\begin{align*}
 &\sum_{I\in g}p_I=1,\qquad \sum_{I\in g}x_I=\mu_g,\qquad ap_I\le x_I\le bp_I,\\
 &C_j=\sum_g w_g\sum_{I\in g:\,a\ge t_j}(x_I-t_jp_I),\\
 &\sum_g w_g\sum_{I\in g} x_I^2/p_I\le M\le
 \sum_g w_g\sum_{I\in g}((a+b)x_I-abp_I).
\end{align*}
Here $0/0=0$. Two support points per cell suffice.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
Assign each boundary atom to one incident cell. Payoffs are affine on each cell. Jensen's inequality and $(s-a)(b-s)\ge0$ give the two moment bounds. The lower perspective is convex by Cauchy--Schwarz.

Use the same interpolation fraction between the lower and upper second moments in every cell, chosen to achieve $M$ in aggregate. For a positive cell of mean $u=x_I/p_I$ the requested variance $v$ belongs to $[0,(u-a)(b-u)]$. For $u>a$ place mass at $a$ and $u+v/(u-a)$ in proportions giving mean $u$. The variance is $v$. Use a point mass for $u=a$. Drawing $Y$ conditionally as a Bernoulli variable completes the construction.
\end{proof}

\section{A scalar inverse formula}
In one group suppress subscripts and suppose $L<t<H$. Let $b=\E(S-t)_+$, $a=b+t-\mu$.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
If $a,b>0$, feasibility requires and suffices that
$I=[b/(H-t),1-a/(t-L)]$ is nonempty. The least variance is
\[
 \frac{b^2}{q}+\frac{a^2}{1-q}-(b-a)^2,
 \qquad q=\operatorname{proj}_{I}\frac b{a+b}.
\]
The largest is $b(H-t)+a(t-L)-(b-a)^2$. Negative deviations are infeasible. If either deviation is zero, require the mean to lie in the remaining one-sided interval. The minimum variance is then zero and the same upper formula holds.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Split the threshold atom arbitrarily between the two sides. Their masses $q,1-q$ must obey the support bounds in $I$. Given these masses the minimum second moment about $t$ is attained at the two conditional means. Differentiation gives the projection formula. To maximize, use only $L,t,H$ with endpoint masses $a/(t-L)$ and $b/(H-t)$. Mixing the two laws fills the interval.
\end{proof}
For $L=0,H=1,\mu=t=1/2$ and $b=1/8$ the variance ranges from $1/16$ to $1/8$. A Brier score below $1/8$ is incompatible with this gain.For heterogeneous groups at a single threshold the smallest variance in Theorem B is a convex function of the proposed gain. Indeed mixing two feasible group laws preserves their mean and mixes both gain and variance linearly. To test an aggregate gain, one can therefore allocate its group contributions by minimizing the weighted sum of these convex functions subject to the gain constraint. For an equality constraint on $B$ one must also check the upper moment at the \emph{same} allocation, as in Theorem A.

\section{The true payoff of an imperfect score}
Write $p=\Pr(Y=1\mid S,G)$. A strict decision earns $(Y-t)\ind_{S>t}$. We now allow $p\ne S$, retaining the score means and supports. In group $g$ give an upper bound $\eta_g$ on $\E(|p-S|\mid G=g)$, and optionally prescribe the event rate $\rho_g$. A forecast threshold may itself carry mass, and rounding such a mass to the wrong side changes the payoff.

Partition each support at the thresholds, assigning every threshold point to the lower interval. Use a singleton at the left endpoint if it is a threshold, and treat singleton ranges separately. A nonsingleton cell $I$ has endpoints $a<b$ and is either $[a,b]$ or $(a,b]$. Each decision indicator is constant on each cell, with value $d_{Ij}$ at threshold $t_j$.

On each cell use three triples $(m,x,y)$ indexed by $z=0,*,1$. They denote mass, first and second score moments, conditional on the group. Define linear entries for each triple by
\[
\begin{array}{c|ccc}
 z & R & D & B'\\ \hline
 0&0&x&y\\
 *&x&0&x-y\\
 1&m&m-x&m-2x+y
\end{array}
\]
Here $R$ is event mass, $D$ is calibration cost before collapsing coincident scores, and $B'$ is Brier cost.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
Proposed net benefits $C_j$ are attainable if and only if the following finite system is feasible. For each group sum over its cells and types:
\[
 \sum m=1,\quad \sum x=\mu_g,\quad \sum R=\rho_g,\quad \sum D\le\eta_g.
\]
Omit the rate constraint when unspecified. Across groups impose
\[
 \sum_g w_g\sum B'=B,\qquad
 \sum_g w_g\sum d_{Ij}(R-t_jm)=C_j.
\]
For every triple impose
\[
 m,y\ge0,\quad am\le x\le bm,\quad x^2\le my,\quad
 \Delta=(a+b)x-abm-y\ge0.
\]
On a left-open cell also require some $h\ge0$ with
$\Delta h\ge (bm-x)^2$.
These are linear and rotated second-order cone constraints. Six scores per cell suffice.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
At fixed score $s$, replace $p\in[0,s]$ by a random choice between $0$ and $s$ of mean $p$. For $p\in[s,1]$ use $s$ and $1$. At a degenerate endpoint use the value itself. Conditional event mass, decision payoffs and Brier cost are affine in $p$, and the absolute deviation is affine on the relevant side. Hence all constraints are preserved. The three choices give the three rows.

The moment constraints for a closed cell follow as in Theorem A, including singleton cells. On $(a,b]$, $\Delta$ is the integral of $(s-a)(b-s)$. Its vanishing forces all mass to be at $b$. This is precisely the extra condition expressed by the existence of $h$.

Conversely ignore zero triples and let $u=x/m$, $v=y/m-u^2$. When $u=b$ take the point mass at $b$. Otherwise put the two conditional atoms at
\[
 b,\qquad u-v/(b-u),
\]
with weights giving mean $u$. The second atom is at least $a$, strictly above it for a left-open interval because then $\Delta>0$. These weights reproduce $v$. Choose the conditional event probability indicated by each row. If several types use the same score, use their conditional mixture. Only the calibration cost may decrease, by Jensen. Thus every upper bound remains valid.
\end{proof}

The open-cell constraint matters even for a single group. Fix mean $t\in(0,1)$, prevalence one and unit calibration tolerance. Set $B=(1-t)^2$. The only score is $S=t$, giving zero payoff at the strict threshold. Assigning the atom artificially to the active cell would give $1-t$. Letting $B$ approach this value from above, two scores $t+\epsilon$ and zero with mean $t$ do have payoffs tending to $1-t$.
\Needspace{6\baselineskip}\section{Questions}
Which conditions on an infinite net benefit curve permit recovery of the score law and its calibration function under joint Brier and calibration constraints? What is the smallest universal per-cell support for the finite problem if both error budgets and event rates are imposed?

\end{document}